\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Fonarev's Minimal Upper-Triangular Lefschetz Collections Are Full on Every Grassmannian},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}
\theoremstyle{definition}
\newtheorem*{rmkplain}{\stmtname}
\newenvironment{rmk}[1]{\renewcommand{\stmtname}{#1}\begin{rmkplain}}{\end{rmkplain}}

\title[Fonarev's minimal Lefschetz collections are full]{Fonarev's Minimal Upper-Triangular Lefschetz Collections Are Full on Every Grassmannian}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25363783}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/WHPFH.FOYLM}{mathpreprints.org/WHPFH.FOYLM}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $\mathbf{k}$ be a field of characteristic zero. For every Grassmannian $\mathrm{Gr}(k,n)$, Fonarev constructed a Lefschetz exceptional collection of equivariant vector bundles built from minimal upper-triangular Young diagrams, and conjectured that it generates the bounded derived category $D^b(\mathrm{Gr}(k,n))$; equivalently, that the phantom category $\mathcal{C}_{k,n}$ of Kuznetsov and Smirnov vanishes. We prove this conjecture for all $1 \le k < n$. Previously it was known only when $\gcd(k,n) = 1$, $k \le 3$, or $n - k = 2$, as recorded in Fonarev's 2024 survey. As consequences, for every prime $p$ and every $n > p$, Kuznetsov and Smirnov's residual category conjecture holds unconditionally for $\mathrm{Gr}(p,n)$: the residual category is zero if $p \nmid n$, and is generated by a completely orthogonal exceptional collection of $n/p$ objects if $p \mid n$ (for $p \ge 5$ dividing $n$ this was previously known only conditionally on $\mathcal{C}_{p,n} = 0$, by their Theorem 3.13). Moreover, among all Lefschetz decompositions of $D^b(\mathrm{Gr}(p,n))$ with respect to $\mathcal{O}(1)$, Fonarev's has a first block of the smallest possible Grothendieck-group rank (new for $p \ge 5$ dividing $n$). Given Kapranov's collection and Fonarev's staircase complexes, the proof is purely combinatorial. In shifted weight coordinates, each of Fonarev's staircase complexes becomes the family of sets obtained by adding to a fixed $(k-1)$-element set one point of a window of $n+1$ consecutive integers, and upper-triangularity becomes the condition that a periodic height function attains its global minimum at the start of a window. A deterministic reduction rule on a finite set of weights containing Kapranov's collection reduces every bundle of that collection to Fonarev's generators through staircase complexes, and an explicit lexicographic Lyapunov function shows that the reduction graph has no cycles.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_fonarev-minimal-lefschetz-grassmannians/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-18, 01:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25363783}{doi:10.5281/zenodo.25363783} (latest \href{https://doi.org/10.5281/zenodo.25363782}{25363782}) $\cdot$ \href{https://github.com/david44hello/paper_fonarev-minimal-lefschetz-grassmannians/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04541}{Hexagon 2612.04541}
\item \textbf{2026-12-23, 16:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25571884}{doi:10.5281/zenodo.25571884} $\cdot$ \href{https://github.com/david44hello/paper_fonarev-minimal-lefschetz-grassmannians/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_fonarev-minimal-lefschetz-grassmannians/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-20-000133} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-20-000133&version=1} registers 1 selected statement, the standalone finite-set staircase propagation theorem underlying Theorem~1.1, on tag \url{https://github.com/david44hello/paper_fonarev-minimal-lefschetz-grassmannians/tree/v1.01/lean} ). 29 of 31 checked statements are proved unconditionally (the weight-coordinate bijections and Kapranov characterization of~Section~2, the orbit-size sum of~Section~1 and divisibility of~Section~3, the combinatorial window and shifted-diagram steps of~Proposition~2.1, Lemmas~3.1, 3.2, 3.4, 4.1, 4.2, 4.3, 5.1, and~5.2, the lexicographic criterion of~Section~3, the invariant-box finiteness and closure of~Section~4 and~Proposition~4.4, the strict Lyapunov monotonicity of~Theorem~5.3 and reduction-graph acyclicity of~Section~5, and the counting formula of~Corollary~1.4), and 2 (the two combinatorial propagation formulations of~Theorem~1.1 (in shifted-set coordinates and in Fonarev's diagram coordinates)) are proved from the unformalized staircase-closure property of a triangulated subcategory in the bounded derived category of Gr(k,n), which in the paper comes from the exactness of Fonarev's staircase complexes in~\cite{Fon13}~Proposition~5.3 and~\cite{KS20}~Proposition~4.10, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The derived category of coherent sheaves on Gr(k,n), Schur functors, Kapranov's fullness theorem~\cite{Kap88,KS20}, the geometric deduction of~Theorem~1.1, Corollaries~1.2 and~1.4 as geometric statements, Remarks~1.3, 1.5, and~3.3, and the worked examples of~Section~6 are not formalized as stated.}
}
\setcounter{footnote}{2}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction and Main Results}

Let \(\mathbf{k}\) be a field of characteristic zero, let \(V\) be an \(n\)-dimensional \(\mathbf{k}\)-vector space, and let \(\mathrm{Gr}(k, V) = \mathrm{Gr}(k, n)\) denote the Grassmannian of \(k\)-dimensional subspaces of \(V\), where \(1 \le k < n\). Let \(\mathcal{U} \subset V \otimes \mathcal{O}\) be the tautological subbundle of rank \(k\), so that \(\mathcal{O}(1) := \det(\mathcal{U}^*) = \Lambda^k \mathcal{U}^*\) is the positive generator of \(\operatorname{Pic}(\mathrm{Gr}(k, n)) \cong \mathbb{Z}\) and the canonical bundle is \(\omega_{\mathrm{Gr}(k, n)} \cong \mathcal{O}(-n)\).

By Kapranov's theorem (\cite{Kap88}; see also \cite[Theorem 3.1]{KS20} and \cite[Theorem 2.11]{Fon13}, dualized), the equivariant vector bundles
\[
\{\Sigma^\lambda \mathcal{U}^* \mid \lambda \in Y_{k,n}\}, \qquad Y_{k,n} := \{\lambda = (\lambda_1, \dots, \lambda_k) \in \mathbb{Z}^k \mid n - k \ge \lambda_1 \ge \dots \ge \lambda_k \ge 0\},
\]
ordered by any total refinement of inclusion, form a full exceptional collection in \(D^b(\mathrm{Gr}(k, n))\) of length \(\binom{n}{k} = \operatorname{rk} K_0(\mathrm{Gr}(k, n))\). Although Kapranov's collection is full, it is far from minimal as a Lefschetz collection with respect to \(\mathcal{O}(1)\) once \(k \ge 2\) and \(n - k \ge 2\).

To construct minimal Lefschetz decompositions of \(D^b(\mathrm{Gr}(k, n))\), Fonarev \cite{Fon13} introduced a cyclic \(\mathbb{Z}/n\mathbb{Z}\)-action on \(Y_{k,n}\) generated by
\[
\lambda \longmapsto \lambda' := \begin{cases}
(\lambda_1 + 1, \lambda_2 + 1, \dots, \lambda_k + 1), & \text{if } \lambda_1 < n - k, \\
(\lambda_2, \lambda_3, \dots, \lambda_k, 0), & \text{if } \lambda_1 = n - k,
\end{cases}
\]
and denoted by \(o(\lambda)\) the cardinality of the \(\mathbb{Z}/n\mathbb{Z}\)-orbit of \(\lambda\). A diagram \(\lambda \in Y_{k,n}\) is called \emph{upper-triangular} (\(\lambda \in Y^u_{k,n}\)) if
\[
\lambda_i \le \frac{(n - k)(k - i)}{k} \qquad \text{for all } i \in \{1, \dots, k\},
\]
and \emph{minimal upper-triangular} (\(\lambda \in Y^{mu}_{k,n}\)) if it is the lexicographically smallest element of \(Y^u_{k,n}\) in its \(\mathbb{Z}/n\mathbb{Z}\)-orbit (\cite[Definitions 3.1 and 3.3, Lemma 3.2]{Fon13}). Defining the subcategories
\[
\mathcal{A}_i := \big\langle \Sigma^\lambda \mathcal{U}^* \;\big|\; \lambda \in Y^{mu}_{k,n},\; i < o(\lambda) \big\rangle \subset D^b(\mathrm{Gr}(k, n)) \qquad (0 \le i \le n - 1),
\]
Fonarev proved \cite[Theorem 4.3]{Fon13} that the sequence \(\mathcal{A}_0, \mathcal{A}_1(1), \dots, \mathcal{A}_{n-1}(n-1)\) is semiorthogonal, yielding a Lefschetz semiorthogonal decomposition
\[
D^b(\mathrm{Gr}(k, n)) = \big\langle \mathcal{C}_{k,n},\; \mathcal{A}_0,\; \mathcal{A}_1(1),\; \dots,\; \mathcal{A}_{n-1}(n - 1) \big\rangle,
\]
where \(\mathcal{C}_{k,n} := \mathcal{A}_{k,n}^\perp\) is the right orthogonal to \(\mathcal{A}_{k,n} := \langle \mathcal{A}_0, \mathcal{A}_1(1), \dots, \mathcal{A}_{n-1}(n-1) \rangle\) (\cite[Equation (3.8)]{KS20}). Because the total number of exceptional objects in \(\mathcal{A}_{k,n}\) equals \(\sum_{\lambda \in Y^{mu}_{k,n}} o(\lambda) = |Y_{k,n}| = \binom{n}{k} = \operatorname{rk} K_0(\mathrm{Gr}(k,n))\), the orthogonal subcategory \(\mathcal{C}_{k,n}\) has vanishing Grothendieck group and Hochschild homology and is called the \emph{phantom category} of \(\mathrm{Gr}(k,n)\) in \cite{KS20}.

Fonarev conjectured (\cite[Conjecture 4.4]{Fon13}; restated as \cite[Conjecture 3.5]{KS20} and \cite[Conjecture 2.23]{Fon24}) that \(\mathcal{A}_{k,n}\) generates \(D^b(\mathrm{Gr}(k,n))\), i.e., that \(\mathcal{C}_{k,n} = 0\) for all \(1 \le k < n\). Previously, this conjecture was established only for \(\gcd(k, n) = 1\) (\cite[Proposition 4.8(1)]{Fon13}), for \(k = 2\) (\cite[Theorem 4.1]{Kuz08}; also \cite[Theorem 4.1 and Remark 4.7]{Fon13}), for \(n - k = 2\) (where \(Y^{mu}_{k,n} = Y^u_{k,n}\), as noted in \cite[Section 2.4]{Fon24}), for \((k, n) = (3, 6)\) (\cite[Proposition 5.7]{Fon13}), and for \(k = 3\) with arbitrary \(n\) (\cite[Proposition A.1]{KS20}). As recorded in \cite[Section 2.4]{Fon24}, the conjecture remained open in all remaining cases, which comprise all pairs \((k, n)\) with \(k \ge 4\), \(n - k \ge 3\), and \(\gcd(k, n) > 1\) (such as \(\mathrm{Gr}(6, 9)\) and \(\mathrm{Gr}(4, 8)\); note that although \(\mathrm{Gr}(6, 9) \cong \mathrm{Gr}(3, 9)\) as varieties, Fonarev's collections on \(\mathrm{Gr}(6, 9)\) and \(\mathrm{Gr}(3, 9)\) are built from different bundles \(\Sigma^\lambda \mathcal{U}^*\) versus \(\Sigma^\mu(V/\mathcal{U})\), so \cite[Proposition A.1]{KS20} does not cover \(\mathrm{Gr}(6, 9)\), and note also that \cite[Theorem 2.24]{Fon24} records fullness for a different minimal Lefschetz basis \(Y^m\) rather than \(Y^{mu}\)).

Our main result settles this conjecture in full generality.

\begin{stmt}{Theorem 1.1}
\textit{For every pair of integers \(1 \le k < n\) and any field \(\mathbf{k}\) of characteristic zero, Fonarev's minimal upper-triangular Lefschetz collection generates \(D^b(\mathrm{Gr}(k,n))\). Equivalently, the phantom category vanishes:}
\[
\mathcal{C}_{k,n} = 0 \qquad \text{and} \qquad D^b(\mathrm{Gr}(k, n)) = \mathcal{A}_{k,n} = \big\langle \mathcal{A}_0,\; \mathcal{A}_1(1),\; \dots,\; \mathcal{A}_{n-1}(n - 1) \big\rangle.
\]
\end{stmt}

Following \cite[Section 3.3]{KS20}, let \(\mathfrak{a} := \mathcal{A}_{n-1} = \langle \Sigma^\lambda \mathcal{U}^* \mid \lambda \in Y^{mu}_{k,n},\; o(\lambda) = n \rangle\) be the rectangular part of \(\mathcal{A}_{k,n}\), and let \(\mathcal{R}_{k,n} := \langle \mathfrak{a}, \mathfrak{a}(1), \dots, \mathfrak{a}(n-1) \rangle^\perp\) be the \emph{residual category} of \(\mathrm{Gr}(k,n)\), whose Grothendieck group has rank
\[
R_{k,n} = -\sum_{\substack{d \mid \gcd(k,n) \\ d > 1}} \mu(d) \binom{n/d}{k/d}
\]
by \cite[Lemma 3.9]{KS20}. Kuznetsov and Smirnov conjectured (\cite[Conjecture 3.10]{KS20}, motivated by a refinement of Dubrovin's conjecture \cite{Dub98}) that \(\mathcal{R}_{k,n}\) is generated by a completely orthogonal exceptional collection of length \(R_{k,n}\). For prime \(k = p\), Conjecture 3.10 was already known unconditionally when \(p \nmid n\) (\cite[Corollary 3.7]{KS20}), when \(p = 2\) (using \cite[Theorem 4.1]{Kuz08}), and when \(p = 3\) (via \cite[Proposition A.1]{KS20}); for every prime \(p \ge 5\) with \(p \mid n\), \cite[Theorem 3.13]{KS20} established the decomposition modulo the vanishing of \(\mathcal{C}_{p,pq}\). Combining Theorem 1.1 with \cite[Theorem 3.13 and Proposition 4.7]{KS20} removes this phantom obstruction for all primes \(p\).

\begin{stmt}{Corollary 1.2}
\textit{Let \(\mathbf{k}\) be a field of characteristic zero. For every prime \(p\) and every integer \(n > p\), Kuznetsov and Smirnov's Conjecture 3.10 holds unconditionally for \(\mathrm{Gr}(p, n)\) (settling all previously conditional cases \(p \ge 5\) with \(p \mid n\)): the residual category \(\mathcal{R}_{p, n}\) vanishes if \(p \nmid n\), and if \(n = pq\) (\(q \ge 2\)) then \(\mathcal{R}_{p, pq} = \langle F_0, F_1, \dots, F_{q-1} \rangle\) is generated by a completely orthogonal exceptional collection of \(q\) objects (vector bundles up to shift), with trivial Serre functor \(S_{\mathcal{R}_{p,pq}} \cong \mathrm{id}\) and induced polarization \(\tau_{\mathcal{R}_{p,pq}}\) permuting the objects \(F_i\) cyclically up to shift.}
\end{stmt}

\begin{rmk}{Remark 1.3}[{Composite \((k, n)\) and \(\mathrm{Gr}(4, 8)\)}]
For arbitrary composite \((k, n)\), Theorem 1.1 eliminates the phantom summand \(\mathcal{C}_{k,n}\) in \cite[Corollary 4.8]{KS20}, so \cite[Conjecture 4.1]{KS20} now directly implies \cite[Conjecture 3.10]{KS20} without any phantom obstruction. In particular, for \(\mathrm{Gr}(4, 8)\), conditional on \cite[Conjecture 4.1]{KS20} (whose verification via two self-dual complexes is sketched in \cite[Remark 4.13]{KS20}), \cite[Corollary 4.8]{KS20} yields that \(\mathcal{R}_{4, 8}\) is generated by a completely orthogonal exceptional collection of length \(R_{4,8} = 6\) with trivial Serre functor \(S_{\mathcal{R}_{4,8}} \cong \mathrm{id}\).
\end{rmk}

Similarly, Theorem 1.1 makes the \(K_0\)-rank minimality bound for prime \(k\) unconditional. Note that \cite[Proposition 4.8(2)]{Fon13} was originally formulated in terms of inclusion-minimality (\cite[Conjecture 4.6]{Fon13}), whereas its counting proof directly establishes \(K_0\)-rank minimality; that \(K_0\)-rank statement was already unconditional for \(p \nmid n\) (\cite[Proposition 4.8(1)]{Fon13}), \(p = 2\) (\cite[Theorem 4.1]{Kuz08}), and \(p = 3\) (\cite[Proposition A.1]{KS20}), and is newly unconditional for \(p \ge 5\) with \(p \mid n\).

\begin{stmt}{Corollary 1.4}
\textit{For every prime \(p\) and every integer \(n > p\), Fonarev's Lefschetz decomposition \(D^b(\mathrm{Gr}(p, n)) = \langle \mathcal{A}_0, \mathcal{A}_1(1), \dots, \mathcal{A}_{n-1}(n-1) \rangle\) is minimal in the \(K_0\)-rank sense: no Lefschetz decomposition of \(D^b(\mathrm{Gr}(p, n))\) with respect to \(\mathcal{O}(1)\) has a starting block of strictly smaller Grothendieck group rank. (Strict minimality under subcategory inclusion would additionally require ruling out a nonzero phantom subcategory inside \(\mathcal{A}_0\), since any proper admissible subcategory \(\mathcal{B}_0 \subsetneq \mathcal{A}_0\) of equal \(K_0\)-rank would produce a nonzero admissible orthogonal \(\mathcal{B}_0^\perp \cap \mathcal{A}_0\) with vanishing \(K_0\), which cannot be excluded by \(K_0\)-rank counting alone in view of \cite{Kra24}.)}
\end{stmt}

\begin{rmk}{Remark 1.5}
Kuznetsov conjectured (\cite[Conjecture 1.10]{Kuz14}) that every exceptional collection of maximal length in a triangulated category generated by a full exceptional collection is automatically full. Although Krah \cite[Theorem 1.1]{Kra24} constructed a counterexample on the blow-up of \(\mathbb{P}^2\) at \(10\) general points, Theorem 1.1 establishes that the fullness prediction of \cite[Conjecture 1.10]{Kuz14} holds for Fonarev's minimal upper-triangular collections on every Grassmannian \(\mathrm{Gr}(k, n)\).
\end{rmk}

\subsection*{Overview of the Proof}

The proof uses only Kapranov's collection and Fonarev's Type-\(A\) staircase complexes (\cite[Proposition 5.3]{Fon13}, \cite[Proposition 4.10]{KS20}), organized through three structural ideas:

\begin{enumerate}
\tightlist
\item
  \textbf{Shifted weight coordinates (Section 2).} Passing from a dominant weight \(\alpha \in \mathbb{Z}^k\) with \(\alpha_1 - \alpha_k \le n - k\) to its \(\rho\)-shifted coordinate set \(X = \{x_1 < \dots < x_k\} \subset \mathbb{Z}\) (\(x_r := \alpha_{k+1-r} + r - 1\)) identifies Kapranov's collection with \(\binom{[0, n-1]}{k}\) and converts every Type-\(A\) staircase complex into the complete single-coordinate family \(\operatorname{St}(S, M) = \{S \cup \{v\} \mid v \in [M - n, M] \setminus S\}\) (Proposition 2.1).
\item
  \textbf{Periodic height profiles (Section 3).} Each \(X \in \mathcal{P}_{k,n}\) is a length-\(n\) window \(W(Z, x_1) = Z \cap [x_1, x_1 + n - 1]\) of the \(n\)-periodic set \(Z = X + n\mathbb{Z}\). Upper-triangularity of \(W(Z, a) - a\) is equivalent to \(a\) achieving the global minimum of the \(n\)-periodic height function \(h_Z(r) = n|Z \cap [0, r-1]| - kr\) (Lemma 3.1). Replacing one residue class of \(Z\) shifts \(h_Z\) by \(\pm n\) on a single cyclic interval (Lemma 3.2), which already yields a short self-contained proof of fullness in \cite[Theorem 4.1]{Fon13} (Remark 3.3).
\item
  \textbf{Canonical reduction and the Lyapunov triple (Sections 4--5).} On the finite box \(\mathcal{I}_{k,n} := \{X \in \mathcal{P}_{k,n} \mid \min(X) \ge 0,\; M(Z_X) \cap [\min(X), n-1] \neq \emptyset\} \supset \operatorname{Kap}_{k,n}\), we assign to each \(X \in \mathcal{I}_{k,n}\) a deterministic state relative to the unique minimal upper-triangular basepoint \(a^*(Z_X) \in [0, o(Z_X) - 1]\): \(\mathrm{BASE}\) (\(x_1 = a^*\), so \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\)), \(\mathrm{TAIL}\) (\(x_1 < a^*\), expanding via \(\operatorname{St}(X \setminus \{x_1\}, x_1 + n)\)), or \(\mathrm{HEAD}\) (\(x_1 > a^*\), expanding via \(\operatorname{St}(X \setminus \{x_k\}, x_k)\)). Using the height-shift identity and a lexicographic shift lemma (Lemma 3.4), we show that \(\mathcal{I}_{k,n}\) is closed under this rule (Proposition 4.4), that the left global-minimum set \(L(X) := M(Z_X) \cap [0, \min(X) - 1]\) weakly shrinks (\(\subseteq\)) along \(\mathrm{HEAD}\) edges and along prefixes of \(\mathrm{TAIL}\) edges (Lemmas 5.1--5.2), and that the Lyapunov triple
  \[
  \Lambda(H) := \big(m(H),\; R_{m(H)}(H),\; -\max(H)\big)
  \]
  strictly increases along every \(\mathrm{HEAD}\)-to-\(\mathrm{HEAD}\) edge and every \(\mathrm{HEAD}\)-to-\(\mathrm{HEAD}\) path through \(\mathrm{TAIL}\) states (Theorem 5.3). Acyclicity of the finite reduction graph implies that every \(X \in \operatorname{Kap}_{k,n} \subset \mathcal{I}_{k,n}\) satisfies \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\), proving Theorem 1.1.
\end{enumerate}

\section{Shifted Weight Coordinates and Staircase Complexes}

Fix integers \(1 \le k < n\) and set \(w := n - k \ge 1\). For any integer tuple \(\alpha = (\alpha_1, \dots, \alpha_k) \in \mathbb{Z}^k\) and \(t \in \mathbb{Z}\), write \(\alpha(t) := (\alpha_1 + t, \dots, \alpha_k + t)\), so that \(\Sigma^{\alpha(t)} \mathcal{U}^* \cong \Sigma^\alpha \mathcal{U}^* \otimes \mathcal{O}(t)\). Define the set of \(\rho\)-shifted weight subsets of diameter less than \(n\):
\[
\mathcal{P}_{k,n} := \big\{ X = \{x_1 < x_2 < \dots < x_k\} \subset \mathbb{Z} \;\big|\; x_k - x_1 \le n - 1 \big\}.
\]
For \(X = \{x_1 < \dots < x_k\} \in \mathcal{P}_{k,n}\), we write \(\min(X) := x_1\) and \(\max(X) := x_k\). The map
\[
X = \{x_1 < \dots < x_k\} \longmapsto \alpha(X) := \big(x_k - (k - 1),\; x_{k-1} - (k - 2),\; \dots,\; x_2 - 1,\; x_1\big)
\]
is a bijection from \(\mathcal{P}_{k,n}\) onto the set of dominant \(\mathrm{GL}(k)\)-weights \(\alpha \in \mathbb{Z}^k\) satisfying \(\alpha_1 \ge \dots \ge \alpha_k\) and \(\alpha_1 - \alpha_k \le w\), with inverse \(\alpha \mapsto \{\alpha_k < \alpha_{k-1} + 1 < \dots < \alpha_1 + (k - 1)\}\). For \(X \in \mathcal{P}_{k,n}\), we denote the corresponding equivariant vector bundle on \(\mathrm{Gr}(k, n)\) by
\[
\mathcal{E}(X) := \Sigma^{\alpha(X)} \mathcal{U}^*.
\]
Twisting by \(\mathcal{O}(t)\) corresponds to uniform translation: \(\mathcal{E}(X + t) \cong \mathcal{E}(X) \otimes \mathcal{O}(t)\), where \(X + t := \{x + t \mid x \in X\}\). Moreover, \(\alpha(X) \in Y_{k,n}\) if and only if \(0 \le \alpha_k\) and \(\alpha_1 \le w\), which is equivalent to \(0 \le x_1\) and \(x_k \le w + k - 1 = n - 1\). Thus Kapranov's collection corresponds bijectively to the \(k\)-element subsets of \([0, n - 1] := \{0, 1, \dots, n - 1\}\):
\[
\operatorname{Kap}_{k,n} := \big\{ X \in \mathcal{P}_{k,n} \;\big|\; X \subset [0, n - 1] \big\} = \binom{[0, n - 1]}{k}.
\]

We now translate Fonarev's Type-\(A\) staircase complexes into \(\mathcal{P}_{k,n}\).

\begin{stmt}{Proposition 2.1}
\textit{Let \(S \subset \mathbb{Z}\) be a \((k - 1)\)-element subset (empty if \(k = 1\)), and let \(M \in \mathbb{Z}\) be an integer satisfying \(\max(S) < M < \min(S) + n\) when \(k \ge 2\) (arbitrary when \(k = 1\)). Set}
\[
\operatorname{St}(S, M) := \big\{ S \cup \{v\} \;\big|\; v \in [M - n,\, M] \setminus S \big\} \subset \mathcal{P}_{k,n}.
\]
\textit{Then there is an exact sequence of \(\mathrm{GL}(V)\)-equivariant vector bundles on \(\mathrm{Gr}(k, n)\) whose \(w + 2\) terms are \(\Lambda^{c_v} V^* \otimes \mathcal{E}(S \cup \{v\})\) as \(v\) runs over \([M - n, M] \setminus S\), with \(c_v = M - v \in \{0, 1, \dots, n\}\) (in particular, as \(\mathbf{k}\)-vector spaces and \(\mathrm{SL}(V)\)-representations, \(\Lambda^{c_M} V^* = \Lambda^0 V^* \cong \mathbf{k}\) and \(\Lambda^{c_{M-n}} V^* = \Lambda^n V^* \cong \mathbf{k}\)). Consequently, for any strictly full (i.e., isomorphism-closed) triangulated subcategory \(\mathcal{T} \subset D^b(\mathrm{Gr}(k, n))\) and either endpoint \(X \in \{S \cup \{M - n\},\, S \cup \{M\}\}\)---and more generally for any thick (idempotent-complete and strictly full) triangulated subcategory \(\mathcal{T}\) and any \(X \in \operatorname{St}(S, M)\)---if \(\mathcal{E}(Y) \in \mathcal{T}\) for all \(Y \in \operatorname{St}(S, M) \setminus \{X\}\), then \(\mathcal{E}(X) \in \mathcal{T}\).}
\end{stmt}

\begin{proof}[Proof]
First check that \(\operatorname{St}(S, M) \subset \mathcal{P}_{k,n}\): for \(k = 1\) this is automatic, and for \(k \ge 2\) the condition \(\max(S) < M < \min(S) + n\) gives \(S \subset [M - n + 1, M - 1]\) (in particular \(\max(S) - \min(S) \le n - 2\)), so every \(v \in [M - n, M] \setminus S\) satisfies \(\max(S \cup \{v\}) - \min(S \cup \{v\}) \le \max(M - \min(S),\, \max(S) - (M - n)) \le n - 1\).

If \(k = 1\), then \(\mathrm{Gr}(1, n) = \mathbb{P}(V)\), \(\mathcal{E}(\{v\}) = \mathcal{O}(v)\), and the tautological Koszul complex \(0 \to \Lambda^n V^* \otimes \mathcal{O}(M - n) \to \Lambda^{n-1} V^* \otimes \mathcal{O}(M - n + 1) \to \dots \to V^* \otimes \mathcal{O}(M - 1) \to \mathcal{O}(M) \to 0\) gives the exact sequence with \(c_v = M - v\).

Assume \(k \ge 2\), and set \(t := M - (n - 1)\) and \(X_{\mathrm{head}} := S \cup \{M\} \in \mathcal{P}_{k,n}\). Let \(\lambda := \alpha(X_{\mathrm{head}}) - (t, \dots, t) \in \mathbb{Z}^k\). Then \(\lambda_1 = (M - (k - 1)) - (M - (n - 1)) = n - k = w\), and \(\lambda_k = \min(S) - (M - n + 1) \ge 0\) because \(M < \min(S) + n\). Hence \(\lambda \in Y_{k,n}\) satisfies \(\lambda_1 = w\).

By \cite[Proposition 5.3]{Fon13} and \cite[Proposition 4.10]{KS20}, there exists an exact sequence of \(\mathrm{GL}(V)\)-equivariant vector bundles on \(\mathrm{Gr}(k, n)\),
\[
0 \longrightarrow \Lambda^n V^* \otimes \Sigma^{\lambda'(-1)} \mathcal{U}^* \longrightarrow \Lambda^{c_w} V^* \otimes \Sigma^{\mu_w} \mathcal{U}^* \longrightarrow \dots \longrightarrow \Lambda^{c_1} V^* \otimes \Sigma^{\mu_1} \mathcal{U}^* \longrightarrow \Sigma^\lambda \mathcal{U}^* \longrightarrow 0,
\]
where \(\lambda'(-1) = (\lambda_2 - 1, \dots, \lambda_k - 1, -1)\) (non-equivariantly \(\Lambda^n V^* \cong \mathbf{k}\)) and, for each \(i \in \{1, \dots, w\}\) with abscissa \(b := w - i \in \{0, \dots, w - 1\}\), the diagram \(\mu_i = \mu(b) \in Y_{k,n}\) is given in column lengths by \cite[Proof of Proposition 5.3]{Fon13} (equivalently, the path jump rule of \cite[Proposition 4.10]{KS20}): its transpose \(\mu(b)^T\) satisfies \(\mu(b)^T_c = \lambda^T_c\) for \(1 \le c \le b\), \(\mu(b)^T_c = \lambda^T_{c+1} - 1\) for \(b + 1 \le c \le w - 1\), and \(\mu(b)^T_w = 0\). Counting columns of length at least \(j\) (\(1 \le j \le k\)) yields the row-length formula
\[
\mu(b)_j = \begin{cases}
\lambda_j, & \text{if } \lambda_j \le b, \\
\max(b,\, \lambda_{j+1} - 1), & \text{if } \lambda_j > b,
\end{cases}
\qquad (1 \le j \le k,\; \lambda_{k+1} := 0),
\]
since for \(\lambda_j \le b\) we have \(\lambda^T_{b+1} < j\) (so no column beyond \(b\) has length \(\ge j\) in either \(\lambda\) or \(\mu(b)\)), while for \(\lambda_j > b\) all \(b\) columns \(1 \le c \le b\) satisfy \(\mu(b)^T_c = \lambda^T_c \ge j\) and a column \(c \in [b + 1, w - 1]\) satisfies \(\mu(b)^T_c \ge j \iff \lambda^T_{c+1} \ge j + 1 \iff c + 1 \le \lambda_{j+1}\), contributing \(\max(0, \lambda_{j+1} - 1 - b)\) additional columns; furthermore \(c_i = |\lambda| - |\mu(b)| \in \{1, \dots, n - 1\}\). We compute the \(\rho\)-shifted sets of all \(w + 2\) terms before twisting by \(\mathcal{O}(t)\). Write \(S_0 := S - t \subset [0, n - 2]\), so \(X_{\mathrm{head}} - t = S_0 \cup \{n - 1\} = \{x_1 < \dots < x_{k-1} < n - 1\}\) with \(x_{k+1-j} = \lambda_j + (k - j)\) for \(1 \le j \le k\).

\begin{itemize}
\tightlist
\item
  \textbf{Head:} The \(\rho\)-shifted set of \(\lambda\) is \(S_0 \cup \{n - 1\}\), with \(c = 0 = (n - 1) - (n - 1)\).
\item
  \textbf{Tail:} For \(\beta := \lambda'(-1)\), we have \(\beta_k = -1\) (giving \(-1\)) and \(\beta_j = \lambda_{j+1} - 1\) for \(1 \le j \le k - 1\), giving \(\beta_j + (k - j) = \lambda_{j+1} + (k - (j + 1)) = x_{k - j} \in S_0\). Thus the \(\rho\)-shifted set of \(\lambda'(-1)\) is \(\{-1\} \cup S_0\), with \(|\lambda| - |\beta| = \lambda_1 + k = n = (n - 1) - (-1)\) and \(\Lambda^n V^* \cong \mathbf{k}\) as a \(\mathbf{k}\)-vector space.
\item
  \textbf{Middle terms:} Fix \(b \in \{0, \dots, w - 1\}\). Since \(\lambda_1 = w > b\), there is a unique largest index \(p \in \{1, \dots, k\}\) such that \(\lambda_p > b\) (so \(\lambda_1 \ge \dots \ge \lambda_p > b \ge \lambda_{p+1} \ge \dots \ge \lambda_k\)).

  \begin{itemize}
  \tightlist
  \item
    For \(j > p\): \(\lambda_j \le b\), so \(\mu(b)_j + (k - j) = \lambda_j + (k - j) = x_{k+1-j} \in S_0\).
  \item
    For \(j < p\): \(\lambda_{j+1} \ge \lambda_p \ge b + 1\), so \(\mu(b)_j = \lambda_{j+1} - 1\) and \(\mu(b)_j + (k - j) = \lambda_{j+1} + (k - j - 1) = x_{k-j} \in S_0\).
  \item
    For \(j = p\): \(\lambda_p > b \ge \lambda_{p+1}\) gives \(\lambda_{p+1} - 1 < b\), so \(\mu(b)_p = b\) and \(\mu(b)_p + (k - p) = b + k - p =: u(b)\).
  \end{itemize}

  If \(p = k\) then \(\lambda_k > b \ge 0\), so \(0 \le b = u(b) < \lambda_k = x_1 \le n - 2\); if \(p < k\) then \(x_{k - p} = \lambda_{p+1} + (k - p - 1) \le b + k - p - 1 < u(b)\), while \(x_{k + 1 - p} = \lambda_p + (k - p) \ge b + 1 + k - p > u(b)\) (for \(p = 1\) this reads \(n - 1 > u(b)\)). Hence in all cases \(u(b) \in [0, n - 2] \setminus S_0\), and the \(\rho\)-shifted set of \(\mu(b)\) is \(S_0 \cup \{u(b)\}\). Moreover, the sum of entries satisfies
  \[
  |\lambda| - |\mu(b)| = \sum_{x \in S_0 \cup \{n-1\}} x - \sum_{y \in S_0 \cup \{u(b)\}} y = (n - 1) - u(b).
  \]
  Because \(p(b)\) is weakly decreasing in \(b\), the function \(u(b) = b + k - p(b)\) is strictly increasing in \(b\). Since \(|[0, n - 2] \setminus S_0| = (n - 1) - (k - 1) = w\), the map \(b \mapsto u(b)\) is a bijection from \(\{0, \dots, w - 1\}\) onto \([0, n - 2] \setminus S_0\).
\end{itemize}

Twisting the exact sequence by \(\mathcal{O}(t)\) translates every \(\rho\)-shifted set by \(+t = M - (n - 1)\), transforming \(\{-1\} \cup S_0\), \(S_0 \cup \{u(b)\}\), and \(S_0 \cup \{n - 1\}\) into \(S \cup \{v\}\) for \(v \in [M - n, M] \setminus S\), with \(c_v = (n - 1) - (v - t) = M - v \in \{0, \dots, n\}\). Since each \(\Lambda^{c_v} V^*\) is a nonzero finite-dimensional \(\mathbf{k}\)-vector space, \(\Lambda^{c_v} V^* \otimes \mathcal{E}(Y) \cong \mathcal{E}(Y)^{\oplus \binom{n}{c_v}}\) belongs to \(\mathcal{T}\) whenever \(\mathcal{E}(Y) \in \mathcal{T}\). Decomposing the exact sequence into distinguished triangles therefore gives \(\Lambda^{c_v} V^* \otimes \mathcal{E}(X) \in \mathcal{T}\) for the remaining term \(X = S \cup \{v\}\). For either endpoint \(v \in \{M - n, M\}\) we have \(\binom{n}{c_v} = 1\), so \(\mathcal{E}(X) \in \mathcal{T}\) directly; for an interior term (\(1 \le c_v \le n - 1\)), \(\mathcal{E}(X)\) is a direct summand of \(\mathcal{E}(X)^{\oplus \binom{n}{c_v}} \in \mathcal{T}\), so \(\mathcal{E}(X) \in \mathcal{T}\) whenever \(\mathcal{T}\) is thick.
\end{proof}

For any \(X = \{x_1 < \dots < x_k\} \in \mathcal{P}_{k,n}\), we define its forward and backward \emph{cyclic window slides}:
\[
\Phi(X) := \{x_2, \dots, x_k, x_1 + n\} \in \mathcal{P}_{k,n}, \qquad \Phi^{-1}(X) := \{x_k - n, x_1, \dots, x_{k-1}\} \in \mathcal{P}_{k,n}.
\]
Setting \(S = X \setminus \{x_1\}\) and \(M = x_1 + n\), Proposition 2.1 gives the staircase complex \(\operatorname{St}(X \setminus \{x_1\},\, x_1 + n)\) connecting its tail \(X\) to its head \(\Phi(X)\); symmetrically, \(\operatorname{St}(X \setminus \{x_k\},\, x_k)\) connects its tail \(\Phi^{-1}(X)\) to its head \(X\).

\section{Periodic Height Profiles and Fonarev's Collections}

Let \(\mathcal{Z}_{k,n}\) be the set of \(n\)-periodic subsets \(Z \subset \mathbb{Z}\) (meaning \(Z + n = Z\)) such that \(|Z \cap [0, n - 1]| = k\). Each \(X \in \mathcal{P}_{k,n}\) generates a unique \(Z_X := X + n\mathbb{Z} \in \mathcal{Z}_{k,n}\). Conversely, for any \(Z \in \mathcal{Z}_{k,n}\) and any \(a \in Z\), the \emph{window of \(Z\) starting at \(a\)} is
\[
W(Z, a) := Z \cap [a,\, a + n - 1] \in \mathcal{P}_{k,n}.
\]
Clearly \(W(Z_X, \min(X)) = X\) for all \(X \in \mathcal{P}_{k,n}\), and \(\Phi(W(Z, a)) = W(Z, a^+)\) where \(a^+ := \min(Z \cap (a, \infty))\). Under the bijection \(Y_{k,n} \leftrightarrow \binom{[0, n-1]}{k} \leftrightarrow \mathcal{Z}_{k,n}\) sending \(\lambda\) to \(Z_\lambda = X_\lambda + n\mathbb{Z}\), Fonarev's cyclic action \(\lambda \mapsto \lambda'\) on \(Y_{k,n}\) corresponds to uniform translation \(Z \mapsto Z + 1\) on \(\mathcal{Z}_{k,n}\): if \(\max(X_\lambda) < n - 1\) then \(X_{\lambda'} = X_\lambda + 1\), whereas if \(\max(X_\lambda) = n - 1\) then \(X_{\lambda'} = \{0\} \cup \{x + 1 \mid x \in X_\lambda \setminus \{n - 1\}\} = (Z_\lambda + 1) \cap [0, n - 1]\). Hence the orbit size \(o(\lambda)\) equals the minimal positive period \(o(Z_\lambda) \mid n\) of \(Z_\lambda\).

For any \(Z \in \mathcal{Z}_{k,n}\), define its \emph{height function} \(h_Z : \mathbb{Z} \to \mathbb{Z}\) by \(h_Z(0) = 0\) and
\[
h_Z(r + 1) - h_Z(r) := \begin{cases}
n - k, & \text{if } r \in Z, \\
-k, & \text{if } r \notin Z.
\end{cases}
\]
Since \(Z\) has period \(o(Z) \mid n\), each interval of length \(o(Z)\) contains \(k \cdot o(Z)/n\) elements of \(Z\), so
\[
h_Z(r + o(Z)) - h_Z(r) = \frac{k \cdot o(Z)}{n}(n - k) + \frac{(n - k) \cdot o(Z)}{n}(-k) = 0;
\]
thus \(h_Z\) is \(o(Z)\)-periodic (and in particular \(n\)-periodic). For any integers \(r_1 \le r_2\),
\[
h_Z(r_2) - h_Z(r_1) = n \cdot |Z \cap [r_1, r_2 - 1]| - k(r_2 - r_1).
\]
Let
\[
M(Z) := \big\{ r \in [0, n - 1] \;\big|\; h_Z(r) = \min_{s \in \mathbb{Z}} h_Z(s) \big\}
\]
be the set of global minima of \(h_Z\) in \([0, n - 1]\). Since \(h_Z\) strictly decreases on \(\mathbb{Z} \setminus Z\) and strictly increases on \(Z\), every local minimum of \(h_Z\) belongs to \(Z\); in particular, \(\emptyset \neq M(Z) \subseteq Z \cap [0, n - 1]\).

\begin{stmt}{Lemma 3.1}
\textit{Let \(Z \in \mathcal{Z}_{k,n}\) and \(a \in Z\), and let \(\lambda(Z, a) := \alpha(W(Z, a) - a) \in Y_{k,n}\).}

\begin{enumerate}
\tightlist
\item
  \textit{The diagram \(\lambda(Z, a)\) is upper-triangular (\(\lambda(Z, a) \in Y^u_{k,n}\)) if and only if \(a \bmod n \in M(Z)\). Moreover, the upper-triangular diagrams in the cyclic orbit of \(Z\) are precisely \(\{\lambda(Z, a) \mid a \in M(Z)\}\).}
\item
  \textit{Define \(M^{\min}(Z) \subseteq M(Z)\) to be the subset of \(a \in M(Z)\) minimizing \(\lambda(Z, a)\) in lexicographic order, and set \(a^*(Z) := \min M^{\min}(Z)\). Then \(a^*(Z) \in [0, o(Z) - 1]\), and as \(Z\) ranges over \(\mathcal{Z}_{k,n}\), the bundles \(\mathcal{E}(W(Z, a^*(Z)))\) are precisely the \(\binom{n}{k}\) generators of Fonarev's minimal upper-triangular collection \(\mathcal{A}_{k,n}\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
\textbf{(1)} Write \(W(Z, a) = \{a = x_1 < x_2 < \dots < x_k < a + n\}\). For each \(r \in \{1, \dots, k\}\), we have \(|Z \cap [a, x_r - 1]| = r - 1\), so \(h_Z(x_r) - h_Z(a) = n(r - 1) - k(x_r - a)\). Setting \(i := k + 1 - r \in \{1, \dots, k\}\), we have \(\lambda(Z, a)_i = (x_r - a) - (r - 1)\), whence
\[
\begin{aligned}
k \lambda(Z, a)_i \le (n - k)(k - i)
&\iff k(x_r - a - r + 1) \le (n - k)(r - 1) \\
&\iff k(x_r - a) \le n(r - 1) \iff h_Z(x_r) \ge h_Z(a).
\end{aligned}
\]
Because \(h_Z\) attains its global minimum on \(Z\) and \(W(Z, a)\) contains a representative of every residue class of \(Z \bmod n\), the inequality \(h_Z(x_r) \ge h_Z(a)\) holds for all \(r = 1, \dots, k\) if and only if \(a \bmod n \in M(Z)\). Under the cyclic action \(Z \mapsto Z - a\), the elements of the cyclic orbit of \(Z\) with \(\lambda_k = 0\) are precisely \(\lambda(Z, a)\) for \(a \in Z \cap [0, n - 1]\) (since every upper-triangular diagram has \(\lambda_k = 0\)), so the upper-triangular diagrams in the orbit are precisely \(\{\lambda(Z, a) \mid a \in M(Z)\}\).

\textbf{(2)} Since \(Z\) has minimal positive period \(o(Z) \mid n\), two elements \(a_1, a_2 \in Z\) satisfy \(\lambda(Z, a_1) = \lambda(Z, a_2)\) if and only if \(a_1 \equiv a_2 \pmod{o(Z)}\). Because \(h_Z\) is \(o(Z)\)-periodic, \(M^{\min}(Z)\) is a single coset modulo \(o(Z)\) intersected with \([0, n - 1]\), so its minimum \(a^*(Z)\) lies in \([0, o(Z) - 1]\). For each \(\mu \in Y^{mu}_{k,n}\) with \(\rho\)-shifted set \(X_\mu \subset [0, n - 1]\) (noting \(\min(X_\mu) = 0\) since \(\mu_k = 0\)) and \(Z_0 := X_\mu + n\mathbb{Z}\), part (1) implies \(0 \in M^{\min}(Z_0)\) and \(o(Z_0) = o(\mu)\). As \(t\) runs over \(\{0, 1, \dots, o(\mu) - 1\}\), the translates \(Z_t := Z_0 + t\) are pairwise distinct in \(\mathcal{Z}_{k,n}\), satisfy \(a^*(Z_t) = t\), and yield \(W(Z_t, a^*(Z_t)) = X_\mu + t\), corresponding to \(\Sigma^\mu \mathcal{U}^*(t)\). Since \(\sum_{\mu \in Y^{mu}_{k,n}} o(\mu) = \binom{n}{k} = |\mathcal{Z}_{k,n}|\), every \(Z \in \mathcal{Z}_{k,n}\) arises uniquely in this way.
\end{proof}

We next record how replacing a single residue class of \(Z\) alters \(h_Z\).

\begin{stmt}{Lemma 3.2}[{Height-Shift Identity}]
\textit{Let \(Z \in \mathcal{Z}_{k,n}\), let \(p \in Z\), and let \(q \in (p, p + n) \setminus Z\). Let \(Z' := (Z \setminus (p + n\mathbb{Z})) \cup (q + n\mathbb{Z}) \in \mathcal{Z}_{k,n}\), and set \(\Delta := h_{Z'}(p) - h_Z(p) \in \mathbb{Z}\). Then for every \(r \in [p + 1, p + n]\):}
\[
h_{Z'}(r) - \Delta = \begin{cases}
h_Z(r) - n, & \text{if } p + 1 \le r \le q, \\
h_Z(r), & \text{if } q + 1 \le r \le p + n.
\end{cases}
\]
\textit{Symmetrically, if \(q \in Z\) and \(p \in (q - n, q) \setminus Z\), and \(Z'' := (Z \setminus (q + n\mathbb{Z})) \cup (p + n\mathbb{Z})\) with \(\widetilde{\Delta} := h_{Z''}(p) - h_Z(p)\), then for every \(r \in [p + 1, p + n]\):}
\[
h_{Z''}(r) - \widetilde{\Delta} = \begin{cases}
h_Z(r) + n, & \text{if } p + 1 \le r \le q, \\
h_Z(r), & \text{if } q + 1 \le r \le p + n.
\end{cases}
\]
\end{stmt}

\begin{proof}[Proof]
Consider \(f(r) := (h_{Z'}(r) - \Delta) - h_Z(r)\) on \([p, p + n]\). By definition \(f(p) = 0\). At \(r = p\), \(p \in Z \setminus Z'\), so \(f(p + 1) - f(p) = -k - (n - k) = -n\). For \(r \in [p + 1, q - 1]\), \(Z\) and \(Z'\) agree at \(r\), so \(f(r + 1) = f(r) = -n\). At \(r = q\), \(q \in Z' \setminus Z\), so \(f(q + 1) - f(q) = (n - k) - (-k) = +n\), giving \(f(q + 1) = 0\). For \(r \in [q + 1, p + n - 1]\), \(Z\) and \(Z'\) agree at \(r\), so \(f(r + 1) = 0\). This proves the first identity; the second follows immediately by swapping \(Z\) and \(Z'\).
\end{proof}

\begin{rmk}{Remark 3.3}[{A short proof of fullness in \cite[Theorem 4.1]{Fon13}}]
For each \(Z \in \mathcal{Z}_{k,n}\), let \(a^u(Z) := \min M(Z) \in [0, n - 1]\). For \(\lambda \in Y^u_{k,n}\) with \(Z_\lambda = X_\lambda + n\mathbb{Z}\), a translate \(Z_\lambda + t\) (\(0 \le t \le n - 1\)) satisfies \(a^u(Z_\lambda + t) = t\) if and only if \(((M(Z_\lambda) + t) \bmod n) \cap [0, t - 1] = \emptyset\) (equivalently, \((M(Z_\lambda) + t + n\mathbb{Z}) \cap [0, t - 1] = \emptyset\)), which holds precisely for \(0 \le t < r(\lambda)\), where \(r(\lambda) := n - \max(M(Z_\lambda) \setminus \{0\})\) (or \(r(\lambda) := n\) if \(M(Z_\lambda) = \{0\}\)); this coincides with Fonarev's support function \(r(\lambda)\) in \cite[Theorem 4.1]{Fon13} (equivalently \(o^u(\lambda)\) in \cite[Theorem 2.19]{Fon24}). Thus Fonarev's larger upper-triangular subcategory is \(\mathcal{A}^u := \langle \mathcal{E}(W(Z, a^u(Z))) \mid Z \in \mathcal{Z}_{k,n} \rangle\).

Set \(\mathcal{S}^u := \{X \in \mathcal{P}_{k,n} \mid 0 \le \min(X) \le a^u(Z_X)\}\); clearly \(\operatorname{Kap}_{k,n} \subset \mathcal{S}^u\). For any \(X \in \mathcal{S}^u\) with \(u := \min(X) < a^u(Z_X)\), consider the staircase complex \(\operatorname{St}(X \setminus \{u\},\, u + n)\) with tail \(X\) and head \(\Phi(X)\). Every other term \(Y = (X \setminus \{u\}) \cup \{z\}\) (\(u < z \le u + n\)) has \(\min(Y) > u\), and we claim \(Y \in \mathcal{S}^u\), i.e., \(a^u(Z_Y) \ge \min(Y)\). For \(z = u + n\) we have \(Z_Y = Z_X\) and \(a^u(Z_X) \ge \min(Y)\) since \(a^u(Z_X) \in Z_X \cap (u, n)\). For \(u < z < u + n\), any \(s \in Z_Y \cap [0, \min(Y) - 1]\) satisfies \(s < u < a^u(Z_X) < n \le s + n < u + n\) (because \(Z_Y \cap [u, \min(Y) - 1] = \emptyset\) as the residue class of \(u\) is removed and \(z - n < u\)) and \(h_{Z_X}(s) > h_{Z_X}(a^u(Z_X))\) strictly. By Lemma 3.2: if \(z \ge s + n\), then both \(a^u(Z_X)\) and \(s + n\) lie in \([u + 1, z]\), giving \(h_{Z_Y}(s) - \Delta = h_{Z_X}(s) - n > h_{Z_X}(a^u(Z_X)) - n = h_{Z_Y}(a^u(Z_X)) - \Delta\); if \(z < s + n\), then \(s + n \in [z + 1, u + n]\), giving \(h_{Z_Y}(s) - \Delta = h_{Z_X}(s) > h_{Z_X}(a^u(Z_X)) \ge h_{Z_Y}(a^u(Z_X)) - \Delta\) (whether \(a^u(Z_X) \le z\) or \(a^u(Z_X) > z\)). Thus \(s \notin M(Z_Y)\), so \(a^u(Z_Y) \ge \min(Y)\) and \(Y \in \mathcal{S}^u\). By downward induction on \(\min(X)\) from \(n - 1\) to \(0\), Proposition 2.1 shows that \(\mathcal{E}(X) \in \mathcal{A}^u\) for every \(X \in \operatorname{Kap}_{k,n} \subset \mathcal{S}^u\), giving \(\mathcal{A}^u = D^b(\mathrm{Gr}(k, n))\).
\end{rmk}

To refine Remark 3.3 from \(a^u(Z)\) to \(a^*(Z) = \min M^{\min}(Z)\), we use a combinatorial criterion for comparing two windows lexicographically after moving a single element.

For two \(k\)-element subsets \(A, B \subset [0, n - 1]\) with \(A \neq B\), let \(A \triangle B := (A \setminus B) \cup (B \setminus A)\). Since \(\lambda(A)_i = a_{k+1-i} - (k - i)\) where \(A = \{a_1 < \dots < a_k\}\), comparing \(\lambda(A)\) and \(\lambda(B)\) in lexicographic order is equivalent to comparing \((a_k, a_{k-1}, \dots, a_1)\) and \((b_k, b_{k-1}, \dots, b_1)\) lexicographically, which in turn is equivalent to
\[
\lambda(A) <_{\mathrm{lex}} \lambda(B) \;\Longleftrightarrow\; \max(A \triangle B) \in B \setminus A.
\]

\begin{stmt}{Lemma 3.4}[{Lexicographic Shift Lemma}]
\textit{Let \(A, B \subset [0, n - 1]\) be \(k\)-element subsets.}

\begin{enumerate}
\tightlist
\item
  \textit{(Left shift.) Suppose \(\lambda(A) <_{\mathrm{lex}} \lambda(B)\), and let \(A' := (A \setminus \{p_A\}) \cup \{q_A\}\) and \(B' := (B \setminus \{p_B\}) \cup \{q_B\}\) where \(p_A \in A\), \(q_A \in [0, n - 1] \setminus A\), \(p_B \in B\), \(q_B \in [0, n - 1] \setminus B\), and \(p_A > \max(q_A, p_B, q_B)\). Then \(\lambda(A') <_{\mathrm{lex}} \lambda(B')\).}
\item
  \textit{(Right shift.) Suppose \(\lambda(A) \le_{\mathrm{lex}} \lambda(B)\), and let \(A' := (A \setminus \{p_A\}) \cup \{q_A\}\) and \(B' := (B \setminus \{p_B\}) \cup \{q_B\}\) where \(p_A \in A\), \(q_A \in [0, n - 1] \setminus A\), \(p_B \in B\), \(q_B \in [0, n - 1] \setminus B\), and \(q_B > \max(p_B, q_A, p_A)\). Then \(\lambda(A') <_{\mathrm{lex}} \lambda(B')\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
\textbf{(1)} Let \(r^* := \max(A \triangle B) \in B \setminus A\). If \(r^* > p_A\), then neither \(A\) nor \(B\) changes on \((p_A, n - 1]\), so \(\max(A' \triangle B') = r^* \in B' \setminus A'\). The case \(r^* = p_A\) is impossible because \(p_A \in A\) whereas \(r^* \in B \setminus A\). If \(r^* < p_A\), then \(A\) and \(B\) agree on \([p_A, n - 1]\), so \(p_A \in A \cap B\); after the replacement, \(A'\) and \(B'\) still agree on \((p_A, n - 1]\), while \(p_A \in B' \setminus A'\) since \(p_A > \max(q_A, p_B, q_B)\). Thus \(\max(A' \triangle B') = p_A \in B' \setminus A'\), giving \(\lambda(A') <_{\mathrm{lex}} \lambda(B')\).

\textbf{(2)} If \(A = B\), then \(A'\) and \(B'\) agree on \((q_B, n - 1]\) while \(q_B \in B' \setminus A'\) (as \(q_B \notin B = A\) and \(q_B > q_A\)), so \(\max(A' \triangle B') = q_B \in B' \setminus A'\). If \(\lambda(A) <_{\mathrm{lex}} \lambda(B)\), let \(r^* := \max(A \triangle B) \in B \setminus A\). If \(r^* > q_B\), then \(\max(A' \triangle B') = r^* \in B' \setminus A'\). The case \(r^* = q_B\) is impossible because \(q_B \notin B\). If \(r^* < q_B\), then \(A\) and \(B\) agree on \([q_B, n - 1]\) (neither contains \(q_B\)), so \(A'\) and \(B'\) agree on \((q_B, n - 1]\) and \(q_B \in B' \setminus A'\), giving \(\max(A' \triangle B') = q_B \in B' \setminus A'\). In all cases \(\lambda(A') <_{\mathrm{lex}} \lambda(B')\).
\end{proof}

\section{\texorpdfstring{The Canonical Reduction Rule and the Invariant Box \(\mathcal{I}_{k,n}\)}{The Canonical Reduction Rule and the Invariant Box I(k,n)}}

We define the \emph{canonical reduction rule} on \(\mathcal{P}_{k,n}\) by partitioning every \(X \in \mathcal{P}_{k,n}\) into one of three states according to the comparison between \(\min(X)\) and \(a^*(Z_X) = \min M^{\min}(Z_X) \in [0, o(Z_X) - 1]\):

\begin{itemize}
\tightlist
\item
  \textbf{\(\mathbf{BASE}\):} \(\min(X) = a^*(Z_X)\). Here \(X = W(Z_X, a^*(Z_X))\), so \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\) by Lemma 3.1(2); \(X\) has no outgoing edges.
\item
  \textbf{\(\mathbf{TAIL}\):} \(\min(X) < a^*(Z_X)\). We expand \(X\) as the tail of \(\operatorname{St}(X \setminus \{\min(X)\},\, \min(X) + n)\), placing directed edges \(X \to Y\) to every \(Y = (X \setminus \{\min(X)\}) \cup \{z\}\) with \(z \in (\min(X),\, \min(X) + n] \setminus X\).
\item
  \textbf{\(\mathbf{HEAD}\):} \(\min(X) > a^*(Z_X)\). We expand \(X\) as the head of \(\operatorname{St}(X \setminus \{\max(X)\},\, \max(X))\), placing directed edges \(X \to Y\) to every \(Y = (X \setminus \{\max(X)\}) \cup \{v\}\) with \(v \in [\max(X) - n,\, \max(X)) \setminus X\).
\end{itemize}

Since \(\mathcal{A}_{k,n}\) is generated by a finite exceptional collection, it is an admissible (hence thick) full triangulated subcategory of \(D^b(\mathrm{Gr}(k, n))\), and moreover every non-\(\mathrm{BASE}\) vertex \(X\) is expanded as an endpoint of its staircase complex. By Proposition 2.1, if \(\mathcal{E}(Y) \in \mathcal{A}_{k,n}\) for every outgoing neighbor \(Y\) of \(X\), then \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\).

Define the \emph{invariant box}
\[
\mathcal{I}_{k,n} := \big\{ X \in \mathcal{P}_{k,n} \;\big|\; \min(X) \ge 0 \quad \text{and} \quad M(Z_X) \cap [\min(X),\, n - 1] \neq \emptyset \big\}.
\]
Note that for every \(X \in \mathcal{I}_{k,n}\) we have \(0 \le \min(X) \le n - 1\) and \(\max(X) \le \min(X) + n - 1 \le 2n - 2\), so \(\mathcal{I}_{k,n}\) is finite. Moreover, if \(X \in \operatorname{Kap}_{k,n}\), then \(X = Z_X \cap [0, n - 1] \supset M(Z_X) \neq \emptyset\), so \(\operatorname{Kap}_{k,n} \subset \mathcal{I}_{k,n}\).

\begin{stmt}{Lemma 4.1}[{Window Lemma}]
\textit{Let \(X \in \mathcal{P}_{k,n}\) satisfy \(0 \le \min(X) \le n - 1\). For every \(s \in Z_X \cap [0, \min(X) - 1]\), we have \(s + n \in X\); in particular, \(\max(X) \ge s + n \ge n\). Consequently, if \(X\) is \(\mathrm{HEAD}\), then \(a^*(Z_X) \le \max(X) - n\) and \(\max(X) \ge n\).}
\end{stmt}

\begin{proof}[Proof]
Since \(s \in Z_X\) and \(0 \le s < \min(X) \le n - 1\), we have \(\min(X) < n \le s + n \le \min(X) + n - 1\). Because \(X = W(Z_X, \min(X)) = Z_X \cap [\min(X), \min(X) + n - 1]\), it follows that \(s + n \in X\), whence \(\max(X) \ge s + n \ge n\). If \(X\) is \(\mathrm{HEAD}\), applying this to \(s = a^*(Z_X) \in Z_X \cap [0, \min(X) - 1]\) yields \(a^*(Z_X) + n \le \max(X)\).
\end{proof}

\begin{stmt}{Lemma 4.2}[{\(\mathbf{TAIL}\) Transition Lemma}]
\textit{Let \(X \in \mathcal{I}_{k,n}\) be \(\mathrm{TAIL}\), with \(u := \min(X) < a := a^*(Z_X) < n\), and let \(X \to Y = (X \setminus \{u\}) \cup \{z\}\) be a \(\mathrm{TAIL}\) edge (\(u < z \le u + n\)).}

\begin{enumerate}
\tightlist
\item
  \textit{If \(z \ge a\), then \(a^*(Z_Y) \ge \min(Y)\), so \(Y\) is \(\mathrm{BASE}\) or \(\mathrm{TAIL}\) (never \(\mathrm{HEAD}\)).}
\item
  \textit{If \(Y\) is \(\mathrm{HEAD}\), then \(a^*(Z_Y) < u < z < a < n\), \(\max(Y) = \max(X)\), \(\min(Y) > \min(X)\), and \(a \in M(Z_Y) \cap [\min(Y), n - 1]\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
Write \(X = \{u = x_1 < x_2 < \dots < x_k\}\). (When \(k = 1\), \(M(Z) = Z \cap [0, n - 1]\) has size \(1\), so every \(X \in \mathcal{I}_{1,n}\) is \(\mathrm{BASE}\); thus any \(\mathrm{TAIL}\) vertex has \(k \ge 2\).) Clearly \(\min(Y) = \min(x_2, z) > u\). Moreover, whenever \(u < z < u + n\), we claim that
\[
Z_Y \cap [u,\, \min(Y) - 1] = \emptyset.
\]
Indeed, \(Z_X \cap (u, x_2) = \emptyset\), the residue class \(u + n\mathbb{Z}\) is removed in forming \(Z_Y\), and the newly added residue class \(z + n\mathbb{Z}\) meets \([u, \min(Y) - 1]\) nowhere since \(z - n < u\) and \(z \ge \min(Y)\).

\textbf{(1)} Assume \(z \ge a\). Since \(a \in Z_X \cap (u, n)\), we have \(x_2 \le a \le z\), so \(\min(Y) = x_2\). If \(z = u + n\), then \(Z_Y = Z_X\), so \(a^*(Z_Y) = a \ge x_2 = \min(Y)\). Assume now \(a \le z < u + n\), and suppose for contradiction that \(b := a^*(Z_Y) < \min(Y) = x_2\). Since \(Z_Y \cap [u, x_2 - 1] = \emptyset\), we must have \(b < u < a < n \le b + n < u + n\). By Lemma 3.2 (with \(p = u\), \(q = z\), constant \(\Delta\)), \(h_{Z_Y}(a) - \Delta = h_{Z_X}(a) - n\) because \(a \in [u + 1, z]\).

\begin{itemize}
\tightlist
\item
  If \(z < b + n\), then \(b + n \in [z + 1, u + n]\), so \(h_{Z_Y}(b) - \Delta = h_{Z_X}(b) \ge h_{Z_X}(a) > h_{Z_X}(a) - n = h_{Z_Y}(a) - \Delta\), contradicting \(b \in M(Z_Y)\).
\item
  If \(z \ge b + n\), then \(b + n \in [u + 1, z]\), so \(h_{Z_Y}(b) - \Delta = h_{Z_X}(b) - n \ge h_{Z_X}(a) - n = h_{Z_Y}(a) - \Delta\). Because \(b \in M(Z_Y)\), equality holds throughout: both \(a\) and \(b\) belong to \(M(Z_X) \cap M(Z_Y)\). Since \(a = a^*(Z_X)\) and \(b \in M(Z_X)\) with \(b < a\), we have \(\lambda(A) <_{\mathrm{lex}} \lambda(B)\), where \(A := W(Z_X, a) - a\) and \(B := W(Z_X, b) - b\). Moreover, \(z \neq b + n\) (as \(b \in Z_X\) and \(z \notin Z_X\)), so \(b < z - n < u < a < n \le b + n < z < u + n < a + n\). Passing from \(Z_X\) to \(Z_Y\) replaces \(p_A := u + n - a\) by \(q_A := z - a < p_A\) in \(A\), and replaces \(p_B := u - b\) by \(q_B := z - n - b < p_B\) in \(B\). Since \(p_A - p_B = n - (a - b) > 0\), we have \(p_A > \max(q_A, p_B, q_B)\). Lemma 3.4(1) yields \(\lambda(W(Z_Y, a) - a) <_{\mathrm{lex}} \lambda(W(Z_Y, b) - b)\), contradicting \(b = a^*(Z_Y)\).
\end{itemize}

Hence \(a^*(Z_Y) \ge \min(Y)\), proving (1).

\textbf{(2)} If \(Y\) is \(\mathrm{HEAD}\), then (1) forces \(u < z < a < n\). Setting \(b := a^*(Z_Y) < \min(Y) = \min(x_2, z)\), the empty intersection \(Z_Y \cap [u, \min(Y) - 1] = \emptyset\) forces \(b < u < z < a < n\). By Lemma 4.1 applied to \(Y\) (noting \(\min(Y) < a < n\)), we have \(\max(Y) \ge n > z\), so \(z < \max(Y)\), which gives \(\max(Y) = \max(X)\). Finally, both \(a\) and \(b + n\) lie in \([z + 1, u + n]\), so Lemma 3.2 gives
\[
h_{Z_Y}(a) - \Delta = h_{Z_X}(a) \le h_{Z_X}(b) = h_{Z_Y}(b) - \Delta = \min h_{Z_Y} - \Delta,
\]
whence \(a \in M(Z_Y)\). Since \(\min(Y) < a < n\), we conclude \(a \in M(Z_Y) \cap [\min(Y), n - 1]\).
\end{proof}

\begin{stmt}{Lemma 4.3}[{\(\mathbf{HEAD}\) Transition Lemma}]
\textit{Let \(X \in \mathcal{I}_{k,n}\) be \(\mathrm{HEAD}\), with \(a := a^*(Z_X) < x_1 := \min(X)\) and \(x_k := \max(X) \ge n\), and let \(X \to Y = (X \setminus \{x_k\}) \cup \{v\}\) be a \(\mathrm{HEAD}\) edge (\(x_k - n \le v < x_k\)).}

\begin{enumerate}
\tightlist
\item
  \textit{If \(v < x_1\), then \(a^*(Z_Y) \le v = \min(Y)\), so \(Y\) is \(\mathrm{BASE}\) or \(\mathrm{HEAD}\) (never \(\mathrm{TAIL}\)).}
\item
  \textit{If \(Y\) is \(\mathrm{TAIL}\), then \(\min(Y) = \min(X)\) and \(\max(Y) < \max(X)\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
Again \(k \ge 2\) since no \(\mathrm{HEAD}\) state exists in \(\mathcal{I}_{1,n}\). By Lemma 4.1, \(0 \le a \le x_k - n \le v\).

\textbf{(1)} Assume \(x_k - n \le v < x_1\), so \(\min(Y) = v\). If \(v = x_k - n\), then \(Z_Y = Z_X\) and \(a^*(Z_Y) = a \le v\). Assume \(x_k - n < v < x_1\), and suppose for contradiction that \(b := a^*(Z_Y) > v\). Because \(X = Z_X \cap [x_1, x_k]\) contains all \(k\) residues of \(Z_X \bmod n\), the interval \((x_k - n, x_1)\) contains no element of \(Z_X\), hence \((v, x_1)\) contains no element of \(Z_Y\). Therefore \(b \ge x_1 > v\), so \(0 \le a \le x_k - n < v < x_1 \le b < n \le a + n \le x_k\).

Both \(b\) and \(a + n\) lie in \([v + 1, x_k]\). By Lemma 3.2 (second identity, with \(p = v\), \(q = x_k\), constant \(\widetilde{\Delta}\)),
\[
h_{Z_Y}(a) - \widetilde{\Delta} = h_{Z_X}(a) + n \le h_{Z_X}(b) + n = h_{Z_Y}(b) - \widetilde{\Delta} = \min h_{Z_Y} - \widetilde{\Delta},
\]
so both \(a\) and \(b\) belong to \(M(Z_X) \cap M(Z_Y)\). In particular, \(a \in M(Z_Y) \subset Z_Y\), whereas the residue class of \(x_k - n\) was removed in forming \(Z_Y\) (as \(x_k - n < v < x_k\)), so \(a \neq x_k - n\), i.e., \(a < x_k - n\) strictly and \(W(Z_Y, a)\) is well-defined.

Since \(a = a^*(Z_X)\), we have \(\lambda(A) \le_{\mathrm{lex}} \lambda(B)\), where \(A := W(Z_X, a) - a\) and \(B := W(Z_X, b) - b\). Moreover, \(x_k < x_1 + n \le b + n\), so \(x_k, v + n \in [b, b + n - 1]\) and \(x_k - n, v \in [a, a + n - 1]\). Passing from \(Z_X\) to \(Z_Y\) replaces \(p_A := x_k - n - a\) by \(q_A := v - a > p_A\) in \(A\), and replaces \(p_B := x_k - b\) by \(q_B := v + n - b > p_B\) in \(B\). Since \(q_B - q_A = n - (b - a) > 0\), we have \(q_B > \max(p_B, q_A, p_A)\). Lemma 3.4(2) gives \(\lambda(W(Z_Y, a) - a) <_{\mathrm{lex}} \lambda(W(Z_Y, b) - b)\), contradicting \(b = a^*(Z_Y)\). This proves (1).

\textbf{(2)} If \(Y\) is \(\mathrm{TAIL}\), then (1) forces \(v > x_1\), so \(\min(Y) = x_1 = \min(X)\), while \(\max(Y) = \max(x_{k-1}, v) < x_k = \max(X)\).
\end{proof}

\begin{stmt}{Proposition 4.4}[{Closure of \(\mathcal{I}_{k,n}\)}]
\textit{The finite set \(\mathcal{I}_{k,n}\) contains \(\operatorname{Kap}_{k,n}\) and is closed under all edges of the canonical reduction rule.}
\end{stmt}

\begin{proof}[Proof]
We already observed \(\operatorname{Kap}_{k,n} \subset \mathcal{I}_{k,n}\). Let \(X \in \mathcal{I}_{k,n}\) and let \(X \to Y\) be an edge.

\begin{itemize}
\tightlist
\item
  \textbf{If \(X\) is \(\mathbf{TAIL}\):} Then \(\min(Y) > \min(X) \ge 0\). If \(Y\) is \(\mathrm{BASE}\) or \(\mathrm{TAIL}\), then \(a^*(Z_Y) \in M(Z_Y) \cap [\min(Y), n - 1]\), so \(Y \in \mathcal{I}_{k,n}\). If \(Y\) is \(\mathrm{HEAD}\), then \(a^*(Z_X) \in M(Z_Y) \cap [\min(Y), n - 1]\) by Lemma 4.2(2), so \(Y \in \mathcal{I}_{k,n}\).
\item
  \textbf{If \(X\) is \(\mathbf{HEAD}\):} Write \(x_1 := \min(X)\), \(x_k := \max(X)\), and \(Y = (X \setminus \{x_k\}) \cup \{v\}\) with \(x_k - n \le v < x_k\). By Lemma 4.1, \(v \ge x_k - n \ge a^*(Z_X) \ge 0\), so \(\min(Y) \ge 0\). If \(Y\) is \(\mathrm{BASE}\) or \(\mathrm{TAIL}\), then \(a^*(Z_Y) \in M(Z_Y) \cap [\min(Y), n - 1]\), so \(Y \in \mathcal{I}_{k,n}\). Suppose \(Y\) is \(\mathrm{HEAD}\), and pick \(c \in M(Z_X) \cap [x_1, n - 1]\) (which exists since \(X \in \mathcal{I}_{k,n}\)). If \(v = x_k - n\), then \(Z_Y = Z_X\) and \(c \in M(Z_Y) \cap [\min(Y), n - 1]\) since \(\min(Y) = v < x_1 \le c\). Assume now \(x_k - n < v < x_k\), and set \(b := a^*(Z_Y) < \min(Y) \le x_1 \le c < n\). Note that \(x_k < x_1 + n \le c + n\), and \(v \neq c\) since \(c \in Z_X\) while \(v \notin Z_X\).

  \begin{itemize}
  \tightlist
  \item
    If \(v < c\), then \(0 \le b < \min(Y) \le v < c \le n - 1\), so \(b \not\equiv v \pmod n\); hence \(b \in Z_Y \setminus (v + n\mathbb{Z}) \subset Z_X\), giving \(b \in Z_X \cap [0, x_1 - 1]\) and thus \(n \le b + n \le x_k\) by Lemma 4.1. Consequently both \(c\) and \(b + n\) lie in \([v + 1, x_k]\), so Lemma 3.2 gives \(h_{Z_Y}(c) - \widetilde{\Delta} = h_{Z_X}(c) + n \le h_{Z_X}(b) + n = h_{Z_Y}(b) - \widetilde{\Delta}\), whence \(c \in M(Z_Y)\).
  \item
    If \(v > c\), then \(x_k < c + n < v + n\), so \(c + n \in [x_k + 1, v + n]\). By Lemma 3.2, \(h_{Z_Y}(c) - \widetilde{\Delta} = h_{Z_X}(c) \le h_{Z_X}(r) \le h_{Z_Y}(r) - \widetilde{\Delta}\) for every \(r \in \mathbb{Z}\), so again \(c \in M(Z_Y)\).
  \end{itemize}

  In both cases \(c \in M(Z_Y) \cap [\min(Y), n - 1]\), so \(Y \in \mathcal{I}_{k,n}\). \qedhere
\end{itemize}
\end{proof}

\section{The Lyapunov Triple and Proof of Theorem 1.1}

For every \(X \in \mathcal{I}_{k,n}\), define the \emph{left global-minimum set}
\[
L(X) := M(Z_X) \cap [0,\, \min(X) - 1].
\]
Note that if \(X \in \mathcal{I}_{k,n}\) is \(\mathrm{HEAD}\), then \(a^*(Z_X) \in L(X)\), so \(L(X) \neq \emptyset\).

\begin{stmt}{Lemma 5.1}[{\(\mathbf{HEAD}\) Subset Monotonicity}]
\textit{For every \(\mathrm{HEAD}\) edge \(X \to Y\) in \(\mathcal{I}_{k,n}\), we have \(L(Y) \subseteq L(X)\).}
\end{stmt}

\begin{proof}[Proof]
Write \(x_1 := \min(X)\), \(x_k := \max(X)\), and \(Y = (X \setminus \{x_k\}) \cup \{v\}\) with \(x_k - n \le v < x_k\). If \(v = x_k - n\), then \(Z_Y = Z_X\) and \(\min(Y) < \min(X)\), so \(L(Y) \subseteq L(X)\). Assume \(x_k - n < v < x_k\), and take any \(s \in L(Y) = M(Z_Y) \cap [0, \min(Y) - 1]\). Pick \(c \in M(Z_X) \cap [x_1, n - 1]\) (using \(X \in \mathcal{I}_{k,n}\)); then \(v \neq c\) and \(x_k < x_1 + n \le c + n\).

\begin{itemize}
\item
  If \(v < c\), then \(0 \le s < \min(Y) \le v < c \le n - 1\), so \(s \not\equiv v \pmod n\); hence \(s \in Z_Y \setminus (v + n\mathbb{Z}) \subset Z_X\), giving \(s \in Z_X \cap [0, x_1 - 1]\) and thus \(n \le s + n \le x_k\) by Lemma 4.1. Therefore both \(c\) and \(s + n\) lie in \([v + 1, x_k]\), so Lemma 3.2 gives
  \[
  h_{Z_X}(s) + n = h_{Z_Y}(s) - \widetilde{\Delta} \le h_{Z_Y}(c) - \widetilde{\Delta} = h_{Z_X}(c) + n,
  \]
  whence \(h_{Z_X}(s) = h_{Z_X}(c) = \min h_{Z_X}\).
\item
  If \(v > c\), then \(c + n \in [x_k + 1, v + n]\), so Lemma 3.2 gives
  \[
  h_{Z_X}(s) \le h_{Z_Y}(s) - \widetilde{\Delta} \le h_{Z_Y}(c) - \widetilde{\Delta} = h_{Z_X}(c) = \min h_{Z_X},
  \]
  whence again \(h_{Z_X}(s) = \min h_{Z_X}\).
\end{itemize}

In both cases \(s \in M(Z_X) \cap [0, x_1 - 1] = L(X)\).
\end{proof}

\begin{stmt}{Lemma 5.2}[{\(\mathbf{TAIL}\) Prefix Monotonicity}]
\textit{For every \(\mathrm{TAIL}\) edge \(X \to Y\) in \(\mathcal{I}_{k,n}\) with \(u := \min(X)\), we have \(L(Y) \cap [0, u - 1] \subseteq L(X)\).}
\end{stmt}

\begin{proof}[Proof]
Let \(a := a^*(Z_X) > u\) and \(Y = (X \setminus \{u\}) \cup \{z\}\) with \(u < z \le u + n\). If \(z = u + n\), then \(Z_Y = Z_X\) and \(L(Y) \cap [0, u - 1] = M(Z_X) \cap [0, u - 1] = L(X)\). Assume \(u < z < u + n\), and take any \(s \in L(Y) \cap [0, u - 1]\). Then \(s \in M(Z_Y)\) and \(u < a < n \le s + n < u + n\).

\begin{itemize}
\item
  If \(z < s + n\), then \(s + n \in [z + 1, u + n]\), so Lemma 3.2 gives
  \[
  h_{Z_X}(s) = h_{Z_Y}(s) - \Delta \le h_{Z_Y}(a) - \Delta \le h_{Z_X}(a) = \min h_{Z_X}.
  \]
\item
  If \(z \ge s + n\), then both \(a\) and \(s + n\) lie in \([u + 1, z]\), so Lemma 3.2 gives
  \[
  h_{Z_X}(s) - n = h_{Z_Y}(s) - \Delta \le h_{Z_Y}(a) - \Delta = h_{Z_X}(a) - n = \min h_{Z_X} - n.
  \]
\end{itemize}

In both cases \(h_{Z_X}(s) = \min h_{Z_X}\), so \(s \in M(Z_X) \cap [0, u - 1] = L(X)\).
\end{proof}

For every \(\mathrm{HEAD}\) vertex \(H \in \mathcal{I}_{k,n}\), define:

\begin{enumerate}
\tightlist
\item
  \(m(H) := \min L(H) \in [0, \min(H) - 1]\) (well-defined because \(a^*(Z_H) \in L(H)\));
\item
  the right-to-left indicator vector of \(H\) inside \([m(H),\, m(H) + n - 1]\):
  \[
  R_{m(H)}(H) := \big(\mathbf{1}_{j \in H}\big)_{j = m(H) + n - 1,\, m(H) + n - 2,\, \dots,\, m(H)} \in \{0, 1\}^n;
  \]
\item
  the \emph{Lyapunov triple}
  \[
  \Lambda(H) := \big(m(H),\; R_{m(H)}(H),\; -\max(H)\big) \in \{0, \dots, n - 1\} \times \{0, 1\}^n \times \mathbb{Z},
  \]
  ordered lexicographically (with standard lexicographic order on \(\{0, 1\}^n\), where \(0 < 1\)).
\end{enumerate}

\begin{stmt}{Theorem 5.3}[{Strict Monotonicity of \(\Lambda\)}]
\textit{Let \(H_1, H_2 \in \mathcal{I}_{k,n}\) be \(\mathrm{HEAD}\) vertices. If either \(H_1 \to H_2\) is a \(\mathrm{HEAD}\) edge, or there is a directed path \(H_1 \to T_0 \to T_1 \to \dots \to T_r \to H_2\) (\(r \ge 0\)) in \(\mathcal{I}_{k,n}\) whose intermediate vertices \(T_0, \dots, T_r\) are all \(\mathrm{TAIL}\), then}
\[
\Lambda(H_2) >_{\mathrm{lex}} \Lambda(H_1).
\]
\end{stmt}

\begin{proof}[Proof]
\textbf{Case 1: \(H_1 \to H_2\) is a \(\mathrm{HEAD}\) edge.} Write \(y_1 := \max(H_1)\) and \(H_2 = (H_1 \setminus \{y_1\}) \cup \{v\}\) with \(y_1 - n \le v < y_1\). By Lemma 5.1, \(L(H_2) \subseteq L(H_1)\), so \(m(H_2) = \min L(H_2) \ge \min L(H_1) = m(H_1)\). If \(m(H_2) > m(H_1)\), then \(\Lambda(H_2) >_{\mathrm{lex}} \Lambda(H_1)\).

Suppose \(m(H_2) = m(H_1) =: m\). By Lemma 4.1 applied to \(m \in L(H_1) \subset Z_{H_1} \cap [0, \min(H_1) - 1]\), we have \(y_1 \ge m + n\). Thus \(H_1 \to H_2\) removes \(y_1 \notin [m, m + n - 1]\) and inserts \(v \in [y_1 - n, y_1) \setminus H_1\) (noting \(y_1 - n \ge m\)).

\begin{itemize}
\tightlist
\item
  If \(v < m + n\), then \(v \in [m, m + n - 1] \setminus H_1\) is added while no element of \([m, m + n - 1]\) is removed, so \(H_2 \cap [m, m + n - 1] = (H_1 \cap [m, m + n - 1]) \cup \{v\}\), giving \(R_m(H_2) >_{\mathrm{lex}} R_m(H_1)\) strictly.
\item
  If \(v \ge m + n\), then \(H_2 \cap [m, m + n - 1] = H_1 \cap [m, m + n - 1]\), so \(R_m(H_2) = R_m(H_1)\), while \(\max(H_2) < y_1 = \max(H_1)\), giving \(-\max(H_2) > -\max(H_1)\) strictly.
\end{itemize}

In all subcases \(\Lambda(H_2) >_{\mathrm{lex}} \Lambda(H_1)\).

\textbf{Case 2: \(H_1 \to T_0 \to T_1 \to \dots \to T_r \to H_2\) (\(r \ge 0\)) with \(T_0, \dots, T_r\) \(\mathrm{TAIL}\).} Set \(u_j := \min(T_j)\) for \(0 \le j \le r\). By Lemma 4.3(2), \(u_0 = \min(H_1)\); by the definition of \(\mathrm{TAIL}\) edges,
\[
\min(H_1) = u_0 < u_1 < \dots < u_r < \min(H_2).
\]
Applying Lemma 5.1 to \(H_1 \to T_0\) and Lemma 5.2 inductively to \(T_0 \to T_1 \to \dots \to T_r \to H_2\) gives
\[
L(H_2) \cap [0,\, u_0 - 1] \subseteq L(T_r) \cap [0,\, u_0 - 1] \subseteq \dots \subseteq L(T_0) \subseteq L(H_1).
\]
Let \(m_1 := m(H_1) < u_0\) and \(m_2 := m(H_2) = \min L(H_2)\). If \(m_2 \ge u_0\), then \(m_2 \ge u_0 > m_1\); if \(m_2 < u_0\), then \(m_2 \in L(H_2) \cap [0, u_0 - 1] \subseteq L(H_1)\), so \(m_2 \ge \min L(H_1) = m_1\). Thus \(m_2 \ge m_1\), and if \(m_2 > m_1\) we are done.

Suppose now that \(m_2 = m_1 =: m\). We show that \(R_m(H_2) >_{\mathrm{lex}} R_m(H_1)\) strictly. Track the elements deleted at each step along the path \(H_1 \to T_0 \to \dots \to T_r \to H_2\):

\begin{itemize}
\tightlist
\item
  At the first step \(H_1 \to T_0\), the deleted element is \(y_1 := \max(H_1) \ge m + n\) (by Lemma 4.1), which lies outside \([m, m + n - 1]\).
\item
  At each subsequent step \(T_j \to T_{j+1}\) (\(0 \le j < r\)) and \(T_r \to H_2\), the deleted element is \(u_j\).
\item
  At the final step \(T_r \to H_2\), by Lemma 4.2(2) the inserted element \(z_r \in H_2 \setminus T_r\) satisfies
  \[
  u_0 < u_1 < \dots < u_r < z_r < a^*(Z_{T_r}) < n \le m + n.
  \]
\end{itemize}

In particular, \(z_r \in [m, m + n - 1]\) is strictly larger than every element of \([m, m + n - 1]\) ever deleted along the path (namely \(u_0, \dots, u_r\)). Two consequences follow immediately:

\begin{enumerate}
\tightlist
\item
  No step from \(H_1\) to \(T_r\) ever deleted \(z_r\), and \(z_r \notin T_r\); therefore \(z_r \notin H_1\), while \(z_r \in H_2\).
\item
  No step from \(H_1\) to \(H_2\) ever deleted any integer \(j \in (z_r,\, m + n - 1]\); therefore \(H_1 \cap (z_r,\, m + n - 1] \subseteq H_2 \cap (z_r,\, m + n - 1]\).
\end{enumerate}

Consequently, reading \([m, m + n - 1]\) from right to left (\(m + n - 1\) down to \(m\)), the largest integer \(j \in [m, m + n - 1]\) at which \(H_1\) and \(H_2\) differ satisfies \(j \ge z_r\) and \(j \in H_2 \setminus H_1\). Hence \(R_m(H_2) >_{\mathrm{lex}} R_m(H_1)\), and therefore \(\Lambda(H_2) >_{\mathrm{lex}} \Lambda(H_1)\).
\end{proof}

\begin{proof}[Proof of Theorem 1.1]
Let \(G\) be the directed graph of the canonical reduction rule restricted to the finite set \(\mathcal{I}_{k,n}\) (well-defined by Proposition 4.4). We claim that \(G\) is acyclic. Suppose for contradiction that \(G\) contains a directed cycle \(C\).

\begin{itemize}
\tightlist
\item
  \(C\) cannot consist solely of \(\mathrm{TAIL}\) vertices, because every \(\mathrm{TAIL}\) edge strictly increases \(\min(X)\).
\item
  Therefore \(C\) contains at least one \(\mathrm{HEAD}\) vertex \(H_0\). Decomposing \(C\) at its \(\mathrm{HEAD}\) vertices writes \(C\) as a closed sequence of \(\mathrm{HEAD}\)-to-\(\mathrm{HEAD}\) edges and \(\mathrm{HEAD}\)-to-\(\mathrm{HEAD}\) paths through \(\mathrm{TAIL}\) vertices. By Theorem 5.3, \(\Lambda\) strictly increases across every segment of this decomposition, yielding \(\Lambda(H_0) >_{\mathrm{lex}} \Lambda(H_0)\), a contradiction.
\end{itemize}

Thus \(G\) is a finite directed acyclic graph whose sinks are precisely the \(\mathrm{BASE}\) vertices in \(\mathcal{I}_{k,n}\). Every \(\mathrm{BASE}\) vertex \(X\) satisfies \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\) by Lemma 3.1(2). By induction along a reverse topological ordering of \(G\) and Proposition 2.1 (applied to the endpoints of staircase complexes in the admissible, hence thick, subcategory \(\mathcal{A}_{k,n}\)), we obtain \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\) for every \(X \in \mathcal{I}_{k,n}\). Since \(\operatorname{Kap}_{k,n} \subset \mathcal{I}_{k,n}\) (Proposition 4.4) and Kapranov's collection \(\{\mathcal{E}(X) \mid X \in \operatorname{Kap}_{k,n}\}\) generates \(D^b(\mathrm{Gr}(k, n))\) (\cite{Kap88}, \cite[Theorem 3.1]{KS20}), it follows that \(\mathcal{A}_{k,n} = D^b(\mathrm{Gr}(k, n))\) and \(\mathcal{C}_{k,n} = \mathcal{A}_{k,n}^\perp = 0\).
\end{proof}

\begin{proof}[Proof of Corollaries 1.2 and 1.4]
For Corollary 1.2, if \(p \nmid n\) then \(\gcd(p, n) = 1\) and \(\mathcal{R}_{p,n} = 0\) by \cite[Corollary 3.7]{KS20}; if \(n = pq\) with \(q \ge 2\), then \cite[Theorem 3.13 and Proposition 4.7]{KS20} give a semiorthogonal decomposition \(\mathcal{R}_{p,pq} = \langle \mathcal{C}_{p,pq}, F_0, \dots, F_{q-1} \rangle\) with \(F_0, \dots, F_{q-1}\) a completely orthogonal exceptional collection of vector bundles (up to shift) permuted cyclically up to shift by \(\tau_{\mathcal{R}_{p,pq}}\), and Theorem 1.1 yields \(\mathcal{C}_{p,pq} = 0\). Since a triangulated category generated by a completely orthogonal exceptional collection over \(\mathbf{k}\) is equivalent to the derived category of a finite reduced scheme (see the proof of \cite[Lemma 3.11]{KS20}), its Serre functor is trivial: \(S_{\mathcal{R}_{p,pq}} \cong \mathrm{id}\).

For Corollary 1.4, let \(D^b(\mathrm{Gr}(p, n)) = \langle \mathcal{B}_0, \mathcal{B}_1(1), \dots, \mathcal{B}_{m-1}(m-1) \rangle\) be any Lefschetz decomposition with respect to \(\mathcal{O}(1)\) (\(\mathcal{B}_0 \supseteq \mathcal{B}_1 \supseteq \dots \supseteq \mathcal{B}_{m-1} \neq 0\)). We claim that \(m \le n\): if \(m > n\), pick a nonzero object \(E \in \mathcal{B}_n \subseteq \mathcal{B}_0\) and set \(d := p(n - p) = \dim \mathrm{Gr}(p, n)\); since \(\omega_{\mathrm{Gr}(p,n)} \cong \mathcal{O}(-n)\), Serre duality gives \(\operatorname{Ext}^d(E(n), E) \cong \operatorname{Hom}(E, E)^* \neq 0\), contradicting the semiorthogonality condition \(\operatorname{Ext}^\bullet(\mathcal{B}_n(n), \mathcal{B}_0) = 0\). Moreover, each \(\mathcal{B}_i(i)\) is a component of a semiorthogonal decomposition of the derived category of the smooth projective variety \(\mathrm{Gr}(p, n)\), hence admissible; so each \(\mathcal{B}_i\) is admissible in \(D^b(\mathrm{Gr}(p, n))\), and therefore in \(\mathcal{B}_0 \supseteq \mathcal{B}_i\), which gives \(\operatorname{rk} K_0(\mathcal{B}_i) \le \operatorname{rk} K_0(\mathcal{B}_0)\). Hence \(\binom{n}{p} = \operatorname{rk} K_0(\mathrm{Gr}(p,n)) = \sum_{i=0}^{m-1} \operatorname{rk} K_0(\mathcal{B}_i) \le n \operatorname{rk} K_0(\mathcal{B}_0)\), so \(\operatorname{rk} K_0(\mathcal{B}_0) \ge \lceil \binom{n}{p}/n \rceil\). On the other hand, Theorem 1.1 shows that \(\langle \mathcal{A}_0, \dots, \mathcal{A}_{n-1}(n-1) \rangle\) is a Lefschetz decomposition of \(D^b(\mathrm{Gr}(p,n))\) with \(\operatorname{rk} K_0(\mathcal{A}_0) = |Y^{mu}_{p,n}|\): when \(p \nmid n\) all orbits have length \(n\), giving \(|Y^{mu}_{p,n}| = \binom{n}{p}/n\); when \(n = pq\), the unique short orbit in \(Y_{p,pq}\) has length \(q < n\) (corresponding to \(Z = q\mathbb{Z}\)), giving \(|Y^{mu}_{p,pq}| = (\binom{pq}{p} - q)/(pq) + 1 = \lceil \binom{pq}{p}/(pq) \rceil\). Thus \(\operatorname{rk} K_0(\mathcal{A}_0) \le \operatorname{rk} K_0(\mathcal{B}_0)\).
\end{proof}

\section{Worked Examples}

We illustrate the canonical reduction rule, the invariant box \(\mathcal{I}_{k,n}\), and the strict monotonicity of \(\Lambda(H)\) on three concrete Grassmannians.

\subsection{\texorpdfstring{\(\mathrm{Gr}(3, 6)\)}{Gr(3, 6)}}

Here \(k = 3\), \(n = 6\), \(w = 3\), and \(Y^{mu}_{3,6} = \{(0,0,0), (1,0,0), (1,1,0), (2,1,0)\}\) with orbit lengths \((6, 6, 6, 2)\). The unique non-minimal upper-triangular diagram is \(\lambda = (2, 0, 0) \in Y^u_{3,6} \setminus Y^{mu}_{3,6}\), whose \(\rho\)-shifted set is \(X = \{0, 1, 4\} \in \operatorname{Kap}_{3,6}\). Its periodic set \(Z_X = \{0, 1, 4\} + 6\mathbb{Z}\) has \(M(Z_X) = \{0, 4\}\) with \(\lambda(Z_X, 0) = (2, 0, 0)\) and \(\lambda(Z_X, 4) = (1, 1, 0)\), so \(a^*(Z_X) = 4 > 0 = \min(X)\) and \(X\) is \(\mathrm{TAIL}\).

Expanding \(X = \{0, 1, 4\}\) via \(\operatorname{St}(\{1, 4\}, 6)\) yields four outgoing neighbors: \(\{1, 2, 4\}\) (\(\mathrm{BASE}\), \(\mathcal{U}^*(1)\)), \(\{1, 3, 4\}\) (\(\mathrm{BASE}\), \(\Lambda^2 \mathcal{U}^*(1)\)), \(\{1, 4, 5\}\) (\(\mathrm{TAIL}\), \(a^* = 4\)), and \(\{1, 4, 6\}\) (\(\mathrm{TAIL}\), \(a^* = 4\)).

\begin{itemize}
\tightlist
\item
  \(\{1, 4, 5\}\) expands via \(\operatorname{St}(\{4, 5\}, 7)\) into four \(\mathrm{BASE}\) vertices: \(\{2, 4, 5\}\), \(\{3, 4, 5\}\), \(\{4, 5, 6\}\), \(\{4, 5, 7\}\).
\item
  \(\{1, 4, 6\}\) expands via \(\operatorname{St}(\{4, 6\}, 7)\) into three \(\mathrm{BASE}\) vertices \(\{3, 4, 6\}\) (\(\mathcal{U}^*(3)\)), \(\{4, 5, 6\}\) (\(\mathcal{O}(4)\)), \(\{4, 6, 7\}\) (\(\Lambda^2 \mathcal{U}^*(4)\)), and one \(\mathrm{HEAD}\) vertex \(H = \{2, 4, 6\}\), which has \(Z_H = \{0, 2, 4\} + 6\mathbb{Z}\), \(M(Z_H) = \{0, 2, 4\}\), \(o(Z_H) = 2\), \(a^*(Z_H) = 0 < 2 = \min(H)\), and \(L(H) = \{0\}\).
\item
  \(H = \{2, 4, 6\}\) expands via \(\operatorname{St}(\{2, 4\}, 6)\) into four \(\mathrm{BASE}\) vertices: \(\{0, 2, 4\}\) (\(\Sigma^{(2,1,0)}\mathcal{U}^*\)), \(\{1, 2, 4\}\), \(\{2, 3, 4\}\), \(\{2, 4, 5\}\).
\end{itemize}

Thus \(\Sigma^{(2,0,0)}\mathcal{U}^* \in \mathcal{A}_{3,6}\) in depth \(3\) from \(X = \{0, 1, 4\}\) (the maximum depth over all of \(\operatorname{Kap}_{3,6}\) is \(4\)), staying inside \(\mathcal{I}_{3,6}\) (which has \(40\) vertices in total, of which \(8\) are \(\mathrm{HEAD}\)).

\subsection{\texorpdfstring{\(\mathrm{Gr}(4, 8)\)}{Gr(4, 8)}}

Here \(k = 4\), \(n = 8\), \(w = 4\), and \(|Y_{4,8}| = 70\). There are \(14\) upper-triangular diagrams and \(10\) minimal upper-triangular diagrams, including two short diagrams: \((2, 2, 0, 0)\) (\(o = 4\)) and \(\theta_{4,8} = (3, 2, 1, 0)\) (\(o = 2\)). The four non-minimal upper-triangular diagrams are \((3, 0, 0, 0)\), \((3, 1, 0, 0)\), \((3, 1, 1, 0)\), and \((3, 2, 0, 0)\). Starting from \(\operatorname{Kap}_{4,8}\), the canonical reduction graph explores \(143\) vertices in \(\mathcal{I}_{4,8}\) (coordinates in \([0, 12]\), maximum depth \(7\)), with only four \(\mathrm{HEAD}\) vertices: \(\{2, 4, 6, 8\}\), \(\{3, 5, 7, 9\}\), \(\{4, 6, 8, 10\}\), and \(\{5, 7, 9, 11\}\) (all translates of \(\theta_{4,8}\)). On the two \(\mathrm{HEAD}\)-to-\(\mathrm{HEAD}\) edges \(\{4, 6, 8, 10\} \to \{2, 4, 6, 8\}\) and \(\{5, 7, 9, 11\} \to \{3, 5, 7, 9\}\), \(m(H)\) stays constant (\(0\) and \(1\) respectively) while \(R_m(H)\) strictly increases (adding \(2\) and \(3\) into \([m, m + 7]\)).

\subsection{\texorpdfstring{A \(\mathbf{HEAD}\)-to-\(\mathbf{TAIL}\)-to-\(\mathbf{HEAD}\) Transition on \(\mathrm{Gr}(6, 16)\)}{A HEAD-to-TAIL-to-HEAD Transition on Gr(6, 16)}}

On \(\mathrm{Gr}(6, 16)\), genuine \(\mathrm{HEAD} \to \mathrm{TAIL} \to \mathrm{HEAD}\) transitions with unchanged \(L(H)\) occur in \(\mathcal{I}_{6,16}\) (which has \(22{,}962\) vertices, \(672\) \(\mathrm{HEAD}\) vertices, \(1{,}040\) \(\mathrm{HEAD}\)-to-\(\mathrm{HEAD}\) edges, and \(24\) \(\mathrm{HEAD}\)-to-\(\mathrm{TAIL}\)-to-\(\mathrm{HEAD}\) paths). Consider
\[
H_1 = \{10, 14, 16, 18, 22, 24\} \longrightarrow T_0 = \{10, 14, 16, 18, 22, 23\} \longrightarrow H_2 = \{11, 14, 16, 18, 22, 23\}.
\]
Here:

\begin{itemize}
\tightlist
\item
  \(H_1\) has \(Z_{H_1} \bmod 16 = \{0, 2, 6, 8, 10, 14\}\), \(M(Z_{H_1}) = \{6, 14\}\), \(a^*(Z_{H_1}) = 6 < 10 = \min(H_1)\), so \(H_1\) is \(\mathrm{HEAD}\) with \(L(H_1) = \{6\}\) and \(m(H_1) = 6\). In \([6, 21]\), \(H_1 \cap [6, 21] = \{10, 14, 16, 18\}\).
\item
  Replacing \(y_1 = 24 \ge 6 + 16 = 22\) by \(v_0 = 23\) yields \(T_0\), which has \(Z_{T_0} \bmod 16 = \{0, 2, 6, 7, 10, 14\}\), \(M(Z_{T_0}) = \{6, 14\}\), and \(a^*(Z_{T_0}) = 14 > 10 = \min(T_0)\) (since \(\lambda(Z_{T_0}, 14) = (7, 5, 5, 2, 1, 0) <_{\mathrm{lex}} (7, 6, 5, 2, 0, 0) = \lambda(Z_{T_0}, 6)\)), so \(T_0\) is \(\mathrm{TAIL}\) with \(L(T_0) = \{6\}\) and \(\min(T_0) = \min(H_1) = 10\).
\item
  Replacing \(u_0 = 10\) by \(z_0 = 11 < 14 = a^*(Z_{T_0})\) yields \(H_2\), which has \(Z_{H_2} \bmod 16 = \{0, 2, 6, 7, 11, 14\}\), \(M(Z_{H_2}) = \{6, 14\}\), and \(a^*(Z_{H_2}) = 6 < 11 = \min(H_2)\) (now \(\lambda(Z_{H_2}, 6) = (7, 6, 5, 3, 0, 0) <_{\mathrm{lex}} (8, 5, 5, 2, 1, 0) = \lambda(Z_{H_2}, 14)\)), so \(H_2\) is \(\mathrm{HEAD}\) with \(L(H_2) = \{6\}\) and \(m(H_2) = 6\).
\end{itemize}

As guaranteed by Theorem 5.3, \(m(H_2) = m(H_1) = 6\), while \(H_2 \cap [6, 21] = \{11, 14, 16, 18\}\) strictly exceeds \(H_1 \cap [6, 21] = \{10, 14, 16, 18\}\) at \(z_0 = 11 > 10\), giving \(R_6(H_2) >_{\mathrm{lex}} R_6(H_1)\) and hence \(\Lambda(H_2) >_{\mathrm{lex}} \Lambda(H_1)\).

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}